\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Five unknowns over finite localisations of the integers},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\allowdisplaybreaks[2]
\newcommand{\resultfiniteS}{For every finite set \(S\) of
rational primes and every computably enumerable set
\(D\subseteq\mathbb N\) one can effectively construct
\(P_S\in\Z[e,h,E,v,X,t]\) such that, at each \(e\in\mathbb N\),
its zero sets in \(R_S^5\) and \(\Z^5\) coincide and are
nonempty exactly when \(e\in D\). In particular the
five-variable decision problem over \(R_S\) is undecidable.}
\title{\bfseries Five unknowns over finite localisations\\of the integers}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each finite set of primes we construct a five-variable
Diophantine representation of any computably enumerable
set over the corresponding localisation of the integers.
At every nonnegative integer input all five coordinates
of every solution are integers.
We use the mixed Pell construction in the preprint of Sun
and Xie.
A congruence on one Pell ordinate detects the sign and
separates the possible denominators at all inverted primes.
The theorem on two primes among fifty admissible linear
forms supplies compatible indices.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The equation \(6X=1\) has no solution in either
\(\Z[1/2]\) or \(\Z[1/3]\), yet has a solution in
\(\Z[1/6]\). Even a construction that prevents new
solutions after inverting each prime separately must
address denominators involving several primes at once.
We ask how to do so with a fixed number of unknowns.

\begin{definition}\label{def:finiteintro57}
Write \(\mathbb N:=\{0,1,\ldots\}\). For a finite set
\(S\) of rational primes put \(P:=\prod_{p\in S}p\)
and \(R_S:=\Z[1/P]\), with empty product one.
The five-variable decision problem over \(R_S\) asks,
given an integer polynomial in five variables, whether
it vanishes at a point of \(R_S^5\).
\end{definition}

The representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} connects Diophantine equations
over the integers to computably enumerable sets.
For subrings of \(\Q\), Poonen~\cite{Poonen03} obtained
undecidability for certain recursive sets of inverted
primes of density one. We fix an arbitrary finite
set and ask how many coordinates a representation needs.
In their preprint Sun and Xie~\cite[Theorem 1.1]{SX}
give a representation with five unrestricted integers,
and another with three unrestricted integers and one
nonnegative integer. The intermediate congruences in the
second construction are essential here. We specify the
input from their proof in Section~\ref{sec:five55}.

\begin{restated}{th:finite57}
\resultfiniteS
\end{restated}

For instance, take \(S=\{2,3\}\). At \(h=1/6,E=0\)
the expression \(h^2+6E^2\) has valuation \(-2\) at
both primes. The two positive factors of
\eqref{eq:gate57} that detect these poles have valuation
pairs \((-157,-156)\) and \((-156,-157)\). Testing the
sum of all four valuations for evenness would miss both
poles. We keep the two parity conditions separate while
using one congruence.

The integer choosing the new modulus can itself acquire
a denominator. Two linear forms with slopes differing
by a factor \(P^d\) detect this last denominator.
We allow \(1\le d\le49\).
The prime theorem in \cite[Lemma 5]{Kim57} supplies
some pair after the original period has been fixed.
Primality enters only in producing witnesses.
Figure~\ref{fig:order57} shows where the two choices
of residues meet.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
\text{original class } n_0\bmod P'
  \arrow[r] \arrow[d] &
 N=N_0N_d,\ (N,P')=1 \arrow[d] \\
 n\equiv n_0\bmod P' \arrow[dr] &
 n\equiv X_*\bmod N^b \arrow[d] \\
 & X=D_n(T)\equiv n\bmod N^b
\end{tikzcd}
\caption{The original period \(P'\) precedes the choice of
\(N\). The Chinese remainder theorem combines the
original class and the class \(X_*\) for the new test.}
\label{fig:order57}
\end{figure}

The polynomial depends on \(S\) and the given enumeration.
It works unchanged over every intermediate ring between
\(\Z\) and \(R_S\), since the two extreme zero sets coincide.
The questions for three and four unrestricted integer
coordinates remain open in this construction.

\section[Detecting denominators]{Detecting denominators at a finite set of primes}\label{sec:gate57}

When several primes are inverted, one quadratic character
can miss two poles of odd order. We use a separate
polynomial for each prime and vary the slope in the
choice of auxiliary modulus. Two successful slopes will
suffice. We first give the entire construction independently
of any Pell equation.

\begin{definition}\label{def:gate57}
Let \(S\ne\varnothing\) be a finite set of rational primes,
\(P=\prod_{p\in S}p\), and \(R_S=\Z[1/P]\).
For \(x\in R_S\setminus\{0\}\) write
\[
 x=\epsilon x_0 \prod_{p\in S}p^{j_p(x)},\qquad
 \epsilon\in\{-1,1\},\quad x_0\in\Z_{>0},\quad (x_0,P)=1 .
\]
Thus \(j_p(x)=v_p(x)\). A prime of \(x\) in \(R_S\)
means a prime of \(x_0\). Congruences in this section
are in \(R_S\) unless otherwise specified.
\end{definition}

Put \(k:=50\). Choose a prime \(s>\max(S\cup\{k\})\)
such that
\[
           s\equiv3\bmod8,\qquad (p/s)=-1\quad(p\in S).
\]
We use Legendre and Jacobi symbols. Such an \(s\)
is obtained by prescribing a nonzero class modulo each
odd \(p\) by quadratic reciprocity, and using Dirichlet's
theorem. The class modulo eight takes care of two.

\subsection{Separating the exponents}

\begin{lemma}\label{lem:aux57}
One can compute \(B_*>1\) coprime to \(sP\) and divisible
by every prime at most \(k\) outside \(S\), with
\(8\mid B_*\) if \(2\notin S\), and a prime
\(r>k\), with the following property.
If
\[
           \epsilon\prod_{p\in S}p^{j_p}\equiv1\bmod B_*,
           \qquad j_p\in\Z,\quad\epsilon=\pm1,
\]
then \(\epsilon=1\) and \(2r\mid j_p\) for every \(p\).
\end{lemma}
\begin{proof}
For each \(p\in S\), choose an odd prime outside
\(S\cup\{s\}\) congruent to one modulo four at which
\(p\) is a nonsquare and every other member of \(S\)
is a square. These choices use reciprocity and Dirichlet's
theorem as above, using the class five modulo eight
when two is to be a nonsquare and one modulo eight
otherwise. Include all these primes in \(B_*\).
The congruence forces every exponent to be even.
Include also an odd prime outside \(S\cup\{s\}\) congruent
to three modulo four to force \(\epsilon=1\).

Choose \(r>s\) prime. For each \(p\in S\) we need a prime
\(\ell_p\) outside \(S\cup\{s,r\}\) congruent to one
modulo \(r\), at which \(p\) is not an \(r\)-th power
but every other member of \(S\) is. To see existence, take
the splitting field over \(\Q\) of the polynomials
\(Z^r-q\), \(q\in S\setminus\{p\}\), together with the
\(r\)-th roots of unity. This field is unramified at \(p\)
by the discriminants. At a prime above \(p\) the polynomial
\(Z^r-p\) is Eisenstein. Adjoining one root therefore gives
a cyclic extension of degree \(r\), since the roots of
unity are present. The resulting field is Galois over
\(\Q\).
Apply Chebotarev's theorem~\cite[Theorem 8.31]{Cheb51}
to the conjugacy class of a nonidentity element of this
relative cyclic group. Each conjugate fixes the first
field and fixes no root of \(Z^r-p\). This gives precisely
the required residue conditions away from the ramified
primes. The primes can be found by enumeration and
tests in the finite fields.

Include all \(\ell_p\) in \(B_*\). In the cyclic group
\(\F_{\ell_p}^{\times}\) modulo \(r\)-th powers the
image of \(p\) has order \(r\). The congruence thus forces
\(r\mid j_p\), including for negative exponents. Taking
the product of the distinct primes selected and the
required small primes, and adjoining the extra factor
of four if \(2\notin S\), proves the lemma.
\end{proof}

\subsection{Two linear forms and one congruence}

Fix any nonzero integer \(W\) divisible by \(B_*\) and
coprime to \(P\). The value of \(W\) may vary with the
data. For \(h,E,v,\alpha\in R_S\) put
\begin{equation}\label{eq:gate57}
\begin{aligned}
 G&:=h^2+P E^2, & \Theta&:=1+(sW)^2P^{52}\alpha,\\
 \Psi_p&:=1+(sW)^2(P^{52}/p)G^{104} \quad(p\in S),&
 F&:=\Theta\prod_{p\in S}\Psi_p,\\
 A_0&:=(s+1)F-s,& N_i&:=A_0+sWFP^i v\quad (0\le i<k).
\end{aligned}
\end{equation}
Fix \(1\le d<k\), and put \(N:=N_0 N_d\).
The subscript on \(N_0\) denotes the form with slope
\(sWF\). We will write \(n_i\) for the positive part of
\(N_i\) prime to \(P\) in Definition~\ref{def:gate57}.

All the \(N_i,\Theta,\Psi_p\) are one modulo \(sW\),
so are nonzero. In particular every prime of \(N\)
is odd, since either \(2\in S\) or \(2\mid W\).
No prime of \(F\) divides \(N\), since \(N_i\equiv-s\bmod F\)
and \(F\equiv1\bmod s\).

Let \(a_1,\ldots,a_t\) consist of \(\Theta\) followed by
the \(\Psi_p\) in increasing order of \(p\).
Take \(D_*:=sB_*P^{51}\), \(b_*:=1+t2^t\).
For any fixed \(b\ge b_*\) the single test is
\begin{equation}\label{eq:test57}
 \begin{aligned}
 \mathcal C_N(X)&:=
  \prod_{\rho}\prod_{\epsilon\in\{-1,1\}^t}
     \left(X-\rho-\sum_{j=1}^t\epsilon_j N^j\sqrt{a_j}\right),
      & N^b&\mid\mathcal C_N(X),
 \end{aligned}
\end{equation}
where \(\rho\) runs over the primitive \(D_*\)-th roots
of unity. The product is an integer polynomial in its
parameters by sign symmetry followed by the resultant
with the cyclotomic polynomial. Thus the only auxiliary
quantity selected apart from \(v,X\) is the member \(d\)
of a fixed finite list.

\begin{lemma}\label{lem:packed57}
If \(X\in R_S\) passes \eqref{eq:test57}, every prime
\(q\) of \(N\) is one modulo \(D_*\) and all \(a_j\)
are nonzero squares modulo \(q\). If \(N\) is a positive
integer coprime to \(P\) and these local conditions hold,
the test holds on an integer residue class modulo \(N^b\).
\end{lemma}
\begin{proof}
At \(q\) all \(a_j\) are units, and \(q\nmid D_*\)
since \(B_*\mid W\). The roots lie in an unramified
extension of \(\Q_q\). The primitive roots reduce to
distinct elements of order \(D_*\). Unless \(X\)
reduces to one of them, the product is a unit.
A match gives \(q\equiv1\bmod D_*\), and the matching
root lies in \(\Q_q\) by simple lifting.

Only the \(2^t\) factors with this root contribute.
If the first nonsquare residue occurs at \(a_j\), the
difference of each such factor and its Frobenius conjugate
has valuation \(j v_q(N)\), by the first changed sign.
Each factor therefore has valuation at most \(t v_q(N)\).
Their sum of valuations is less than \(b v_q(N)\).
This proves necessity. Conversely choose a primitive
root of unity and the indicated square roots by Hensel
lifting at each \(q\). Take \(X\) congruent to their
prescribed sum with all plus signs to precision
\(q^{b v_q(N)}\). The Chinese remainder theorem combines
these conditions.
\end{proof}

\begin{proposition}\label{prop:reverse57}
Suppose \(h,E,v,X,\alpha\in R_S\), where \(\alpha\) is
integral whenever \(h,E\) are integral. If \eqref{eq:test57}
holds, then
\[
 h,E,v\in\Z,\qquad \alpha\ge0,\qquad
 N_0,N_d\in\Z_{>0},\qquad \gcd(N_0N_d,P)=1 .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:packed57} we have \(n_i\equiv1\bmod D_*\)
for \(i=0,d\). Since \(N_i\equiv1\bmod B_*\),
Lemma~\ref{lem:aux57} gives
\begin{equation}\label{eq:unit57}
       N_i=n_i\prod_{p\in S} p^{j_p(N_i)},\qquad
                       2r\mid j_p(N_i) .
\end{equation}
In particular \(N_i>0\). We next claim for each test
entry \(a=\sigma a_0\prod_{p\in S}p^{j_p(a)}\) that
\begin{equation}\label{eq:char57}
                      \sigma=(-1)^{\sum_{p\in S}j_p(a)} .
\end{equation}
The positive integer \(a_0\) is odd. At every prime
of \(n_0\), each of \(-1\) and the primes of \(S\)
is a square by the congruence modulo \(D_*\) and
reciprocity. Thus \((a_0/n_0)=1\) by the square tests.
Since \(n_0\equiv1\bmod4\) and \(N_0\equiv-s\bmod a_0\),
\eqref{eq:unit57} and reciprocity give
\[
           1=(n_0/a_0)=(-s/a_0)=(a_0/s).
\]
This includes \(a_0=1\) or \(n_0=1\), with Jacobi symbol
one at denominator one. Comparing with \(a\equiv1\bmod s\)
now gives \eqref{eq:char57} by the choice of \(s\).

At \(q\in S\) the nonzero terms of \(G\) have opposite
valuation parities when both occur. Thus \(G\) has a
pole exactly when \(h\) or \(E\) does. For \(G\ne0\)
the valuation of the second term of \(\Psi_p\) at \(q\) is
\[
              52-\mathbf1_{p=q}+104v_q(G).
\]
It never vanishes. Hence the valuation of \(\Psi_p\)
is even at every \(q\ne p\) in \(S\) and odd at \(p\)
exactly for a pole of \(G\) there. The same conclusion
holds for \(G=0\). Since \(\Psi_p>0\), \eqref{eq:char57}
rules out the pole at \(p\). Applying this to every \(p\)
gives \(h,E\in\Z\). Thus \(\alpha\in\Z\) and \(\Theta\)
is a unit at every \(p\in S\). By \eqref{eq:char57} the
sign of \(\Theta\) is positive, so \(\alpha\ge0\).

Now \(F\equiv A_0\equiv1\bmod P^{51}\) in \(\Z\).
If \(v_p(v)<0\) at any \(p\in S\), the first form gives
\(j_p(N_0)=v_p(v)\), since \(sWF\) is a unit at \(p\).
This is a negative multiple of \(2r\). As \(1\le d<r\),
the second form gives \(j_p(N_d)=v_p(v)+d<0\), contradicting
\eqref{eq:unit57}. Hence \(v\) is integral.

For \(p\in S\), \(N_d\equiv1\bmod p\). Consequently
\(N_d=n_d\equiv1\bmod P^{51}\) as integers. Subtraction
of \(A_0\) gives \(P^{51-d}\mid v\), so \(P\mid v\)
and \(N_0\) is also a unit at every prime of \(S\).
\end{proof}

\begin{proposition}\label{prop:forward57}
For integral \(h,E,\alpha\) with \(\alpha\ge0\) and
any prescribed positive integer \(P'\), there is a
\(d\in\{1,\ldots,k-1\}\) and there are infinitely many
integers \(v\) such that \(N_0,N_d\) are distinct primes
coprime to \(P'P\) and \eqref{eq:test57} holds on an
integer residue class of \(X\) modulo \(N^b\).
\end{proposition}

\begin{proof}
We use the two-prime theorem for fifty admissible
linear forms in the formulation of
\cite[Lemma 5]{Kim57}. This is the Maynard--Tao and
Polymath result for forms with possibly different leading
coefficients. We use no specified pair of forms.

The integer \(F\) is positive and \(F\equiv1\bmod D_*\),
since \(sB_*\mid sW\). Consider the \(k\) linear forms
\[
          A_0+s|W|F P^i D_* z,\qquad 0\le i<k .
\]
They have positive coefficients since \(A_0\ge1\).
They are pairwise nonproportional and primitive.
Indeed \(A_0\) is one modulo \(s|W|\) and every prime
of \(P\), and \(A_0\equiv-s\bmod F\), with \(s\nmid F\).
At every prime at most \(k\) all values are units.
At any larger prime each form rules out at most one
class, proving admissibility. Hence for infinitely many
positive integers \(z\) at least two values are prime.
Fix a pair \(i<j\) occurring infinitely often and omit
values at most \(P'P\). Put
\[
      v=\operatorname{sgn}(W)P^iD_*z,\qquad d=j-i .
\]
These two values are precisely \(N_0,N_d\) and both
are one modulo \(D_*\). This shift in the slope uses
the freedom to choose \(v\) after the pair is known.

Each \(a_j\) is a positive odd integer congruent to one
modulo \(s\). For either prime \(q\) we have
\[
            (a_j/q)=(q/a_j)=(-s/a_j)=(a_j/s)=1
\]
because \(q\equiv1\bmod4\) and \(q\equiv-s\bmod a_j\).
The converse in Lemma~\ref{lem:packed57} now gives the
claimed class.
\end{proof}

\begin{example}\label{ex:two57}
Let \(S=\{2,3\}\), \(P=6\), \(s=67\). We have
\(67\equiv3\bmod8\) and \((3/67)=-1\).
Take \(W\) as in the construction, \(h=1/6,E=0\).
Then \(G=1/36\). The valuations are
\[
 \begin{array}{c|rr}
       & \Psi_2 & \Psi_3\\ \hline
 v_2   & -157 & -156\\
 v_3   & -156 & -157
 \end{array}
\]
by subtracting \(208\) from \(51\) or \(52\).
The sum of all four valuations is even, whereas the
sum in each column is odd. Thus testing just the sign
relation for the product misses this obstruction.
For a separate example take \(h=E=\alpha=0\), so
\(F=A_0=1\). Choose \(r=71,d=17,v=6^{-142}\).
At both two and three the valuations of \(N_0,N_{17}\)
are \(-142,-125\). The first is divisible by \(2r\)
and the second is not. The second slope therefore rules
out this denominator.
\end{example}

\section[The integer construction]{The integer construction used in the reduction}\label{sec:five55}

Proposition~\ref{prop:forward57} allows us to avoid a given
period. We explain where that period comes from and why
we can change the fast Pell equation after fixing it.
We rely on the construction of Sun and Xie, including
their proof of the existence of suitable slow data.

\subsection{Two recurrences and their moduli}
For \(n\in\Z\), define \(T_n,D_n\) over the integers by
\[
      T_n(t)+zD_n(t)=(t+z)^n,\qquad z^2=t^2-1 .
\]
The inverse is \(t-z\). Thus \(D_{-n}=-D_n\),
\(T_{-n}=T_n\), \(T_n(1)=1\) and \(D_n(1)=n\).
We call \(T_n\) the half-trace and \(D_n\) the ordinate.

Fix a computably enumerable \(D\subseteq\mathbb N\).
Use the Davis--Putnam--Robinson and Matiyasevich
theorem~\cite{DPR,Mat} to choose a polynomial with parameter
\(e\) representing \(D\) by nonnegative integer witnesses.
One may ensure nonconstant dependence on these witnesses by
adding a fresh square to the square of the equation.
We recall the data used from the finitely many choices
of coefficients in~\cite[Proposition 9.3, pp.~58--63]{SX}.
Each such choice is called a chart. All constant exponents
are fixed before the input \(e\) is given.

In \cite[Proposition 9.1 and Lemmas 9.3--9.4]{SX},
the layout determines a power of two \(Q\ge8\), an even
step \(C\) divisible by \(2Q\) and a polynomial \(V_0\)
with \(V_0(0)\ne0\). One can include additional fixed
factors in \(C\) by inserting their prime divisors in
the constant list in the construction of \(V_0\).
The slow multiplier \(V\) is a sufficiently high even
power of \(V_0(A)\). The construction takes
\[
 \begin{aligned}
 c(e)&:=1+M_{\rm base}(e+1),\\
 A&:=A_{\rm seed}\,c(e)^2
       \prod_{i=1}^4(1+iB_0c(e))^2
       (1+18K_{\rm base}(e+1)^2).
 \end{aligned}
\]
Here \(A_{\rm seed}\) is sufficiently large, nine modulo
eighteen and one modulo \(Q\). At their respective choice
steps \(B_0,M_{\rm base},K_{\rm base}\) may be required
to be multiples of an additional fixed integer. This keeps
the lower bounds for the polynomial clearings. In particular,
\(B_0\) is a multiple of six, and a prime dividing two
distinct factors \(1+iB_0c(e)\) would divide \(B_0(i-j)\)
and hence \(B_0\), which is impossible. The factors and
\(c(e)\) remain units at the primes of \(V_0(0)\) by the
prescribed multiples of \(B_0,M_{\rm base}\).
Thus one can keep a residue of the seed at a specified
prime power throughout the input range.

For a slow parameter \(h\), a first monic root \(Y\), and
an independent residual \(E\), put
\[
 \Delta=A^2-1,\quad \omega=\sqrt\Delta,\quad
 \lambda=A+\omega,\quad u=V(e)h,\quad
 Y^2=1+\Delta u^2,\quad Z=Y+\omega u .
\]
The positive integer polynomial \(V\) is the slow multiplier
of~\cite[Lemma 9.4]{SX}. Write
\(R+\omega H=\lambda Z^C\), where \(4\mid C\).
The parent units have the form \(\lambda Z^{C2^i}\).
The raw moduli come from ordinates of odd index and
half-traces of even index, with the prescribed powers
including \(H^4\). Here the indices refer to powers of
\(\lambda\) on integral trajectories.
Write \(B\) for the main product, \(Z_0=\sum_i V_iB_i\)
for the weighted sum of complementary products, and
\(H_\star\) for the polynomial cutoff. With the fixed
weight exponents \(\kappa\ge J\) use
\[
         \alpha=(H-H_\star(e))B^2-16E^2H^{2(\kappa-J)} .
\]
This is exactly~\cite[(9.16)]{SX} on substituting
\(E=XZ_0-B\ell\). We keep \(E\) as a variable and impose
\(B\mid XZ_0-E\). Thus \(\ell\) is recovered by division.
The original \(X=2x+1\) is recovered from our unrestricted
\(X\) by the test \(Q\mid X-\gamma\), where
\(\gamma=1+Q/2\) and \(Q\ge8\).

For clarity, the following properties of the integer
construction are used.
\begin{enumerate}
\item The programmed half-trace \(T_0=T_0(e,h,Y,E)\)
is a polynomial with denominators depending only on \(e\),
integral for integral slow data and residual. It is greater
than one and congruent to one modulo \(3\) and \(Q\).
The remaining variable tests are congruences in the fast
pair \(X,J_f\), with coefficients integral on these slow
data. They use the raw nonmixed moduli and mixed moduli
\(K'=K/\rho_K(A)\) obtained by removing the whole seed.
The test modulo \(K'\) uses the difference between \(J_f\)
and its prescribed half-trace. See~\cite[Lemmas 9.4,
9.5, 9.9]{SX}. Use their full powers for every port.
Include the test modulo \(B\) just described. The original
orientation test is \(3\mid J_f-1\).
\item On integral data with \(\alpha\ge0\), if the tests
hold with \(X=D_n(T_0)\) and \(J_f=T_n(T_0)\), then
the source has a solution. Here \(n\) may be signed.
The test modulo \(Q\) excludes zero.
\item Conversely a source solution supplies a chart, fixed
integral slow data and residual with \(\alpha>0\), and a
class \(n_0\bmod P'\) of fast indices, \(P'>0\), on which
the tests hold for the same two polynomial sequences.
This is the common class in~\cite[Corollary 9.1 and
pp.~61--63]{SX}. We may include the periods modulo the
full moduli by taking a subclass containing one successful
index. Such periods exist by the invertible Pell recurrence.
\end{enumerate}
These are inputs from the preprint. Only the two polynomials
\(D_n,T_n\) and the indicated moduli are used to transport
tests to a new base. No assumption on the distribution of
successful indices is needed beyond the stated class.

The raw moduli include the full supports from
\cite[(4.4) and Lemmas 9.4--9.5]{SX}. An ordinate used
as a modulus occurs as a power of a parent ordinate.
Other measured ordinates occur in the numerators.
Away from a fixed computable set of primes the different
supports are pairwise coprime on integral slow data.
Indeed the odd parent indices are pairwise coprime by
the choice of \(C\) and the slow congruences. Their
ordinates satisfy strong divisibility. At an odd prime
away from the discriminant, a vanishing half-trace at index
\(2^f\tau\) with \(\tau\) odd requires the order of the
unit to have two-part \(2^{f+2}\). This separates the
distinct depths and also separates them from the
odd-index ordinates. At odd primes of the discriminant
half-traces are units. Powers at a single support are
grouped into its prescribed test. Replacing a modulus
by a divisor preserves the separation.

We express a congruence as a fraction whose denominator
is the modulus and whose numerator is the discrepancy.
The divisions for mixed supports use the whole seed
\(\rho_K\) and a nonzero polynomial clearing \(\delta_K\).
Since \(\rho_K^2\delta_K\mid V\), reduction at the
seed gives \(K/\rho_K\) and \((1-K/\rho_K)/\delta_K\)
as integral values on the integer data.
All coefficient denominators depend only on the input
and are nonzero at its allowed values. A product
of their squares gives a positive polynomial clearing.
We check these divisions again before the slow
coordinates have been proved integral.

\subsection{A dyadic Pell calculation}

We need the following fact when two is inverted. In
this lemma write \(R_2:=\Z[1/2]\).

\begin{lemma}\label{lem:dyadicpell56}
Let \(t>1\) be an integer. Suppose either \(t\) is even,
or \(t\equiv1\bmod8\) and \(v_2(t^2-1)\) is odd.
For any \(J,X\in R_2\) with \(J^2=1+(t^2-1)X^2\) there
is a signed integer \(n\) with
\(J=\pm T_n(t)\) and \(X=D_n(t)\).
\end{lemma}
\begin{proof}
For even \(t\), a pole of \(X\) would give
\((J/X)^2\equiv-1\bmod4\) in \(\Z_2\), which is impossible.
Thus \(X,J\in\Z\). In \(\Z[\sqrt{t^2-1}]\) the least
norm-one unit greater than one has ordinate one, since
\(t+\sqrt{t^2-1}\) has this ordinate and the positive
ordinate increases with the unit above one. The assertion
follows by taking powers.

In the other case put \(t^2-1=2^{2a}D\) with \(v_2(D)=1\).
A pole of \(2^aX\) would make the valuation of \(J^2\)
negative and odd. Hence \(2^aX,J\in\Z\). Take the least norm-one unit
\(u+w\sqrt D>1\) in \(\Z[\sqrt D]\) and write
\[
 t+2^a\sqrt D=(u+w\sqrt D)^m,\qquad
                 2^a=wD_m(u),\qquad m\ge1 .
\]
The least unit exists because the displayed left side is
available and units in a bounded interval above one have
bounded integral coefficients. Dividing by an appropriate
power of the least unit reduces any such unit to the
interval from one up to, but excluding, the least unit.
This proves the power assertion.
If \(m\) is odd, \(D_m(u)\) is odd and so equals one.
This implies \(m=1\) by the recurrence. If \(m=2j\), then
\(D_m(u)=2T_j(u)D_j(u)\), so \(T_j(u)>1\) is a power of
two. This would give \(t=2T_j(u)^2-1\equiv-1\bmod8\).
Thus \(m=1\) and the assertion follows as before.
\end{proof}

\section[Integral witnesses]{Integral witnesses over finite localisations}\label{sec:local57}

Let \(S\) be a nonempty finite set of rational primes,
\(P=\prod_{p\in S}p\) and \(R_S=\Z[1/P]\).
We use the test of Section~\ref{sec:gate57} to obtain a
single polynomial whose solutions over \(R_S\) all have
integer coordinates. The slow Pell equation must retain
its congruence moduli at every inverted prime, even if that
prime divides a period used at another prime. The fast
equation must recover an integer index before we read
the original congruences. We use two auxiliary odd primes
whether or not \(2,3\) belong to \(S\).

\subsection{The slow Pell equation at several primes}

For a computably enumerable set \(D\subseteq\mathbb N\)
use the finite list of charts from the mixed construction
of Sun and Xie~\cite[Proposition 9.3]{SX}, recalled in
Section~\ref{sec:five55}. Retain the slow base \(A\),
the multiplier \(V\), the exponent \(C\), the dyadic
modulus \(Q\ge8\), and the notation
\[
 \Delta=A^2-1,\quad \omega=\sqrt\Delta,\quad
 \lambda=A+\omega,\quad u=Vh,\quad
 Y^2=1+\Delta u^2,\quad Z=Y+\omega u .
\]
Write \(R+\omega H=\lambda Z^C\).
For the independent residual \(E\) retain the test
\(B\mid XZ_0-E\) and the sign expression
\[
       \alpha=(H-H_\star(e))B^2-16E^2 H^{2(\kappa-J)} .
\]
Write \(L_0\) for the product of all the raw moduli,
including \(B\) and the full powers used there, excluding
the orientation moduli \(3,Q\). Write \(T_0\)
for the programmed half-trace.

First choose an odd prime \(\ell_0>3\) outside \(S\).
In the choice of \(C\) in \cite[Lemmas 9.3--9.4]{SX},
include \(\ell_0^2-1\) and every \(p+1\) for odd \(p\in S\)
as factors. As there, include their prime divisors in the
fixed list used to form \(V_0\) from the outset. Choose
a second prime \(\ell\notin S\), distinct from \(\ell_0\),
with \(\ell\equiv1\bmod Q\). This can be done after \(Q\)
is fixed since no factor depending on \(\ell\) is needed
in \(C\).

For odd \(p\in S\) prescribe \(A\equiv0\bmod p\) if
\(p\equiv3\bmod4\). If \(p\equiv1\bmod4\), choose
\(\xi_p\) of order \((p+1)/2\) in the norm-one group
of \(\F_{p^2}^\times\) and prescribe
\[
                    A\equiv(\xi_p+\xi_p^{-1})/2\bmod p .
\]
This residue lies in \(\F_p\), whereas \(\xi_p\) does
not, since the order is odd and greater than one.
In both cases \(\Delta\) is a nonsquare unit modulo \(p\).
Choose an integer \(j\ge2\) with \(Q\mid2^{2j}\) and require
\[
    A\equiv1+2^{2j}\pmod{2^{2j+1}},\qquad
    A\equiv9\bmod18,\qquad \ell_0\ell\mid A .
\]
The condition at three, if present, agrees with the
residue modulo eighteen.

All these prescriptions hold simultaneously for every
input. Indeed choose \(A_{\rm seed}\) arbitrarily large
in the specified classes and include \(2^{2j+1}P\) in
the fixed multiples for \(B_0,M_{\rm base},K_{\rm base}\)
at their respective choice steps in the seed formula
of Section~\ref{sec:five55}. The factors multiplying
\(A_{\rm seed}\) are then one modulo \(2^{2j+1}\) and at
the odd primes of \(S\). The argument there for the centre
factors, the clearing polynomials and the lower bound
on \(A\) applies without change. These choices preserve
the integer construction and depend only on the chart
and \(S\).

\begin{lemma}\label{lem:slow57}
Let \(e\in\mathbb N\) and \(h,E\in R_S\).
On a rational slow branch we have \(Vh,Y\in\Z\) and
\[
              L_0\in\Z,\qquad \gcd(L_0,2P\ell_0\ell)=1 .
\]
The programmed half-trace belongs to \(R_S\), as do the
old test numerators when the fast pair belongs to \(R_S^2\).
If \(h,E\in\Z\), these quantities are integral for integral
fast data.
\end{lemma}
\begin{proof}
The monic equation gives \(Y\in R_S\). A pole of \(u\)
at an odd \(p\in S\) would give
\((Y/u)^2\equiv\Delta\bmod p\), which is impossible.
Thus \(u,Y\in\Z[1/2]\). We have \(A\equiv1\bmod8\) and
\(v_2(\Delta)=2j+1\). Lemma~\ref{lem:dyadicpell56} gives
\(u,Y\in\Z\) and \(Z=\pm\lambda^i\) for a signed integer
\(i\). In particular all the parent indices are odd.
The recurrence at the odd base \(A\) makes the raw
ordinate and half-trace moduli odd.

For every odd \(p\in S\), reduction of \(Z\) belongs to
the norm-one group of \(\F_{p^2}^\times\), so \(Z^C=1\)
there. Thus every parent \(\lambda Z^{C2^a}\) reduces to
\(\lambda\) and has ordinate one. When \(p\equiv3\bmod4\)
the relation \(\lambda^2=-1\) shows that every even power
has half-trace \(\pm1\). In the other case \(\lambda\) has
odd order, so no power has zero half-trace, since its square
would then be \(-1\). These assertions cover all raw
supports in Section~\ref{sec:five55}. In particular the
ordinate moduli are powers of the parent ordinates themselves.
At \(\ell_0,\ell\) we have \(\lambda^2=-1\) in the quadratic
coefficient algebra, which suffices for all odd-index
ordinates and all even-index half-traces.

No coprimality of \(V\) with \(P\) was used. In the coefficient
algebra over \(R_S\), we have \(Z^C\equiv1\bmod V\), by
\(u=Vh\), \(Y^2=1+\Delta u^2\) and the evenness of \(C\).
The whole-seed divisions used for \(T_0\) are therefore valid
in \(R_S\). Explicitly, for a mixed support \(K\), seed
\(\rho_K\) and clearing \(\delta_K\), we have
\[
     K\equiv\rho_K\bmod\rho_K^2\delta_K,\qquad
     K/\rho_K,\ (1-K/\rho_K)/\delta_K\in R_S ,
\]
since \(\rho_K^2\delta_K\mid V\).
The remaining operations on the slow data and the fast
pair are ring operations as in Section~\ref{sec:five55}.
For integral \(h,E\) the original integer calculation
applies. In particular \(\alpha\) is then an integer.
\end{proof}

\subsection{The fast index and the sign test}

Let \(B_*,k,b_*\) be as in Section~\ref{sec:gate57}.
Use \eqref{eq:gate57} for each \(1\le d<k\) with
\[
               W=(B_*\ell\ell_0 L_0)^2,\qquad
               N=N_0N_d .
\]
Fix an integer \(b\ge b_*\). By Lemma~\ref{lem:slow57}
the integer \(W\) is nonzero and prime to \(P\) on every
rational slow branch. The congruence \(N\equiv1\bmod W\)
in \(R_S\) ensures that \(N\) has no prime outside \(S\)
in common with the raw moduli or the auxiliary primes.
In particular \(N\ne0\).

Choose \(\zeta\in\F_\ell^\times\) of order \(Q\) and put
\[
 a_\ell=(\zeta+\zeta^{-1})/2,\qquad
 d_\ell=(\zeta-\zeta^{-1})/2,\qquad
 \gamma=1+Q/2.
\]
Choose a positive even integer \(c>1\) satisfying
\[
 c\equiv 1\bmod\ell_0,\qquad
 c\equiv a_\ell\bmod\ell,\qquad
 c\equiv1+p\pmod{p^2}\quad(p\in S,\ p\text{ odd}).
\]
Set \(U=2\ell_0\ell\prod_{p\in S,\ p\ {\rm odd}}p^2\),
\(j_0=\varphi(U)\), and
\begin{equation}\label{eq:trace57}
\begin{aligned}
 T_*&:=T_0+L_0^{j_0}(c-T_0)+U L_0^{2j_0}(1+T_0^2),\\
 T&:=1+N^b(T_*-1).
\end{aligned}
\end{equation}
Use the fast equation \(J_f^2=1+(T^2-1)X^2\) together
with the test \eqref{eq:test57}. Keep the original tests
at the raw and stripped supports, including \(B\mid XZ_0-E\).
Replace the orientation at three and the test modulo \(Q\)
by
\begin{equation}\label{eq:orient57}
 J_f\equiv1\bmod\ell_0,\qquad
 J_f\equiv T_\gamma(a_\ell)\bmod\ell,\qquad
 X\equiv D_\gamma(a_\ell)\bmod\ell .
\end{equation}
Use fixed integer lifts of the residues in these tests.

\begin{lemma}\label{lem:fast57}
Suppose \(h,E,v\in\Z\) on a rational slow branch and
\(N\) is a positive integer prime to \(P\).
Every fast solution in \(R_S^2\) is integral. Under
\eqref{eq:orient57} it has the form
\[
              (J_f,X)=(T_n(T),D_n(T)),\qquad
              n\equiv\gamma\bmod Q .
\]
Conversely, every such signed index satisfies
\eqref{eq:orient57}. At the same index all the raw and
stripped congruences transfer between \(T\) and \(T_0\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:slow57}, \(T_0\) is integral and \(L_0\)
is prime to \(U\). The positive quadratic term in
\eqref{eq:trace57} gives \(T_*>1\), and Euler's theorem
gives \(T_*\equiv c\bmod U\). Since \(N\equiv1\bmod W\)
now holds in \(\Z\), we have \(T>1\) and
\[
 \begin{gathered}
 T\equiv T_0\bmod L_0,\qquad T\equiv1\bmod N^b,\\
 T\equiv1\bmod\ell_0,\qquad T\equiv a_\ell\bmod\ell .
 \end{gathered}
\]
At each odd \(p\in S\) we have \(v_p(T^2-1)=1\),
since \(T-1=N^b(T_*-1)\), \(p\nmid N\), and
\(T_*\equiv1+p\bmod p^2\). A pole of \(X\) would give
a negative odd valuation on the right of the fast equation.
Thus \(J_f,X\) are integral away from two. If \(2\in S\),
then \(N\) is odd and \(T_*\) is even, so \(T\) is even.
A pole of \(X\) at two would imply
\((J_f/X)^2\equiv-1\bmod4\) in \(\Z_2\). This proves
integrality at every prime.

The least positive norm-one unit above one in
\(\Z[\sqrt{T^2-1}]\) has ordinate one, hence the fast pair
is \((\pm T_n(T),D_n(T))\) for a signed index \(n\).
As \(T_n(1)=1\), the first condition of \eqref{eq:orient57}
selects the positive sign. The other two conditions are
equivalent to \(n\equiv\gamma\bmod Q\), since
\[
            T_n(a_\ell)\pm d_\ell D_n(a_\ell)=\zeta^{\pm n}
\]
and \(d_\ell\ne0\). This is the required residue of
\(D_n(T_0)\) modulo \(Q\), as \(T_0\equiv1\bmod Q\).
The original orientation at three also holds for \(T_n(T_0)\).
Finally \(T\equiv T_0\bmod L_0\) transfers the remaining
tests by polynomial evaluation, since each stripped modulus
divides its raw support.
\end{proof}

\subsection{Recovering the five integer coordinates}

We give the terminal argument over \(R_S\), including the
separation estimate at all inverted primes. As in
Section~\ref{sec:five55}, write each divisibility as a
fraction \(f_i\) required to belong to the ring. Use the
actual supported moduli and the three fractions from
\eqref{eq:orient57}. Include the single fraction with
denominator \(N^b\) from \eqref{eq:test57}.
For \(l\) fractions put
\[
                   \tau:=\sum_{i=1}^l b_0^{i-1} f_i^l ,
\]
where \(b_0\) is the squarefree product of the fixed
exceptional primes of \cite[Lemma 9.1]{SX} enlarged by
\(2,3,\ell_0,\ell\) and the primes in \(S\).

Suppose first that \(h,E,v,X\in R_S\), both Pell roots are
rational and \(\tau\in R_S\). Lemma~\ref{lem:slow57} and
\eqref{eq:trace57} give \(T\in R_S\), hence \(J_f\in R_S\)
by its square. At a prime outside \(S\) dividing \(N\),
only the fraction from \eqref{eq:test57} can have a pole.
Indeed all previous numerators belong to \(R_S\), and all
previous denominators are units at that prime. A pole of
this fraction would give a summand of negative valuation,
since \(v_q(b_0)\le1\) at every prime \(q\).
It follows that \eqref{eq:test57} holds in \(R_S\).

Now Proposition~\ref{prop:reverse57} gives \(h,E,v\in\Z\),
\(\alpha\ge0\), and a positive integer \(N\) prime to \(P\).
Lemma~\ref{lem:fast57} gives \(X,J_f\in\Z\) before we
select the sign of the half-trace. The original support
separation from \cite[Lemmas 9.4--9.5]{SX} applies at this
stage. At an ordinary prime outside \(S\) at most one
fraction can have a pole. At an exceptional prime outside
\(S\) all nonzero summands have distinct valuations modulo
\(l\), so no pole can cancel. Thus all tests hold in \(R_S\).
Their numerators are now integral and every denominator
is prime to \(P\), by the two lemmas and the choice of
the auxiliary primes. Therefore every test holds in \(\Z\)
and \(\tau\in\Z\). In particular \eqref{eq:orient57} holds,
so the signed index transfers to \(T_0\).

To realise this argument with one equation, put
\(z=(e,h,E,v,X)\). Choose a positive polynomial \(F_1(e)\)
clearing the coefficients of \(T\) in the parameters and
\(Y\), as in Section~\ref{sec:five55}. With \(J'=F_1J_f\)
use the two monic equations
\[
        Y^2=1+\Delta(Vh)^2,\qquad
        (J')^2=F_1^2+\big((F_1T)^2-F_1^2\big)X^2 .
\]
They give a free algebra of rank four over \(\Z[z]\).
Clear the test fractions and the input and constant
denominators to write \(\tau=\Omega/\Pi\) in polynomial
representatives.

For \(e\in\mathbb N\) and \(h,E,v,X\in R_S\), we check
that \(\Pi\) is nonzero on every complex branch, without
assuming rationality of \(Y,J'\). Reduce at a place above
\(\ell_0\). The parameters and \(Y\) are integral there.
The residue of \(Y\) lies in \(\F_{\ell_0^2}\), since
\(Y^2\) reduces to a member of \(\F_{\ell_0}\). Over this
quadratic residue field extension the formal coefficient
algebra with \(\omega^2=-1\) is a product of two fields.
The components of \(Z\) multiply to one. As
\(\ell_0^2-1\mid C\), we have \(Z^C=1\) in this algebra.
Each parent reduces to \(\omega\), and every required
parent ordinate and even-power half-trace is a unit.
This handles the raw supports and hence proves nonvanishing
of every stripped support as well. The expression \(\alpha\)
is integral at this place. Since \(\ell_0\mid W\),
\eqref{eq:gate57} gives \(N_0\equiv N_d\equiv1\) in the
residue field. All remaining denominator factors are
nonzero input or constant factors by the choice of the
slow base and the clearings. Thus \(\Pi\ne0\) on every
branch.

For a positive integer \(a\) to be fixed, take
\[
 g:=\sum_{i=0}^4 P^i z_i^{10},\qquad
 L:=\big((1+P)(1+Pg^2)\big)^a .
\]
Use the determinant of multiplication by
\[
                 \Pi(t-L^2Y-LJ')-\Omega
\]
in the rank-four algebra. At a specialisation it vanishes
exactly when \(t=L^2Y+LJ'+\tau\) on some complex branch.
Indeed noninvertibility in a finite complex algebra is
detected by its maximal ideals, and the denominator was
shown nonzero on every branch.

For the separation argument let
\[
 H_\infty=\max(2,\|z\|_\infty),\qquad
 H_p=\max(1,\|z\|_p)\ (p\in S),\qquad
 H_*=H_\infty\prod_{p\in S}H_p ,
\]
where the norms are maximum norms. At the real place,
positivity gives \(|L|_\infty\ge H_\infty^a\).
At \(p\in S\), the nonzero terms of \(g\) have distinct
valuations modulo ten. If \(H_p=p^m>1\), this gives
\(v_p(g)\le4-10m\), and hence \(|L|_p\ge H_p^a\).
If \(H_p=1\) the base of \(L\) is a unit at \(p\).

There is an effective constant \(c_1\), independent of
\(a,z,t\), such that all conjugates of \(Y,J',\tau\)
are bounded by \(H_*^{c_1}\) at every indicated place.
For the monic roots apply successive polynomial root
bounds. For \(\Pi^{-1}\), the determinant of multiplication
by \(\Pi\) is a nonzero element of \(R_S\). The product of
its absolute values over \(S\cup\{\infty\}\) is therefore
at least one. The upper bounds at these places give lower
bounds for each individual absolute value, and the adjugate
bounds the inverse matrix. One obtains a sufficient exponent from the fixed degrees
and coefficient sums.

Suppose the determinant vanishes at a tuple over \(R_S\).
Compare the terminal identity with any conjugate under
\(\sigma\) and divide by \(L\). At every embedding over a
place in \(S\cup\{\infty\}\), this gives
\[
            |L(Y-Y^\sigma)|\le H_*^{c_1+2}.
\]
At every remaining finite place the roots are integral by
monicity, and \(L\) is integral there too. If
\(Y\ne Y^\sigma\), the product formula with weights normalised
by the number field degree gives
\[
              1\le H_*^{(|S|+1)(c_1+2)-a}.
\]
Choose \(a>(|S|+1)(c_1+2)\). It follows that \(Y\) is rational.
Subtracting the conjugate identity again without dividing
by \(L\) proves rationality of \(J'\) in the same way.
Monicity now gives \(Y,J'\in R_S\), and the terminal
identity gives \(\tau\in R_S\).

\begin{theorem}\label{th:finite57}\resultfiniteS\end{theorem}
\begin{proof}
For \(S=\varnothing\) the assertion follows by restriction
to \(\Z\) from the nonempty case with \(S=\{2\}\).
For nonempty \(S\) take the product of the determinants over the finite list
of charts and differences \(1\le d<k\). Each \(R_S\)-zero
gives a rational branch with \(\tau\in R_S\), hence
\(h,E,v,X\in\Z\) and \(\tau\in\Z\) by the calculation above.
Now \(L,Y,J'\in\Z\) and the terminal identity gives \(t\in\Z\).
The sign \(\alpha\ge0\) and the transferred index at \(T_0\)
give \(e\in D\) by the reverse implication of the mixed
construction.

Conversely take the true chart, fixed integral slow data
and residual, and successful index class \(n_0\bmod P'\)
from Section~\ref{sec:five55}. We may take \(Q\mid P'\),
so \(n_0\equiv\gamma\bmod Q\). Apply
Proposition~\ref{prop:forward57} with this \(P'\).
It supplies a difference \(d\), an integer \(v\), and a
class modulo \(N^b\) for \eqref{eq:test57}, with \(N\)
a positive integer prime to \(P'P\). Choose a positive
index \(n\) in that class with \(n\equiv n_0\bmod P'\).
Set \(J_f=T_n(T)\) and \(X=D_n(T)\). We have
\(X\equiv n\bmod N^b\), since \(T\equiv1\bmod N^b\).
Thus the new test holds in \(\Z\). Lemma~\ref{lem:fast57}
gives all other tests. The terminal identity gives an integer
\(t\), completing the construction. Finally take \(D\)
undecidable.
\end{proof}

\begin{example}\label{ex:primes57}
We give the two-prime step for \(S=\{2,3\}\).
This calculation concerns Proposition~\ref{prop:forward57}
alone. In that proposition \(W\) may be any allowed
multiple of \(B_*\). Take \(s=67\),
\(r=71\) and \(W=B_*\). The quadratic tests at
\(109,89\) isolate \(2,3\) respectively. Use \(79\)
for the sign and \(48991,32377\) for the two tests of
\(71\)-st powers. Multiplying these five primes and
all primes from \(5\) to \(47\) gives
\[
            W=124578337717068771283781470892455.
\]
With \(h=E=\alpha=0\) all three radicands are one.
Here \(D_*=67W6^{51}\) and \(b_*=25\). Taking \(z=3\)
gives a prime pair at indices \(0,4\).
Thus \(v=3D_*\), \(d=4\), and
\[
        N_0=1+3(67W)^2 6^{51},
        \qquad N_4=1+3(67W)^2 6^{55}.
\]
The decimal digits of each integer continue on successive lines.
\[
 \begin{aligned}
 N_0&=\begin{aligned}[t]
  &\mathtt{101360721444866633521957677850944995552}\\
  &\mathtt{210128438290220431303352824551589585796}\\
  &\mathtt{9427457126271078450208754892801}
 \end{aligned}\\[4pt]
 N_4&=\begin{aligned}[t]
  &\mathtt{131363494992547157044457150494824714235}\\
  &\mathtt{664326456024125678969145260618860103192}\\
  &\mathtt{8377984435647317671470546341068801}
 \end{aligned}
 \end{aligned}
\]
For each of these integers \(q\) one verifies
\(61^{q-1}\equiv1\bmod q\) and
\(\gcd(61^{(q-1)/p}-1,q)=1\) for every prime
\(p\mid 6\cdot67W\). These are all prime divisors
of \(q-1\). Hence the order of \(61\) modulo every
prime divisor of \(q\) is \(q-1\), proving primality.
In particular \(61^{(q-1)/D_*}\) has order \(D_*\)
modulo \(q\).

Lift these roots of unity to precision \(q^{25}\) and let
\(\rho\) be their common Chinese remainder class modulo
\(N^{25}\), where \(N:=N_0N_4\).
The least nonnegative representative of
\(\rho+N+N^2+N^3\bmod N^{25}\) has \(18196\) binary
digits. It satisfies \eqref{eq:test57} by the all-positive
choice of signs. The complete reduction chooses a multiple
\(W\) incorporating the original Pell moduli and selects
the primes after the period is known.
\end{example}

\begin{example}\label{ex:local57}
For a calculation of the local conditions take
\(S=\{3,5\}\), \(Q=32\), \(\ell_0=23\), \(\ell=97\)
and \(j=3\). The integers \(A=9296577\), \(C=2112\)
satisfy the local requirements. Indeed \(A\) reduces to
\(65\bmod128\), \(9\bmod18\), \(2\bmod5\), and to zero
at both auxiliary primes. The discriminant \(A^2-1\) is
a nonsquare modulo three and five. At five the slow unit
has order three, since its polynomial reduces to
\(x^2+x+1\). Here \(C\) is divisible by \(4,6,528\),
and \(\gcd(C,15)=3\). Nevertheless each parent has ordinate
one at both inverted primes. At \(97\) take \(\zeta=19\).
Then \(19^{16}\equiv-1\bmod97\), \(a_\ell=81\), and
\((T_{17}(81),D_{17}(81))\equiv(16,96)\bmod97\).
This pair selects exactly the indices \(17\bmod32\).
The calculation concerns the local conditions alone.
A full chart also has its own lower bounds and fixed
divisibilities on \(A,C\).
\end{example}

The polynomial may depend on \(S\). The argument uses the
finiteness of \(S\) both to prescribe the local Pell data
and to choose the separation exponent.

\section*{Reproducing the calculations}
Run \path{python3 -B checks/check_gate57.py} and
\path{python3 -B checks/check_local57.py} and compare the
output with \path{checks/gate57.json} and
\path{checks/local57.json}, allowing for the Python version.
The checks cover local examples, the two primality
certificates and the residue calculation. They do not
construct a complete Sun--Xie polynomial.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}